\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{
  pdftitle={Sign Regularity and Hall Conditions for Grassmann-Necklace Polynomials},
  pdfauthor={Adam Guetz},
  pdfsubject={External-review proof candidates on sign regularity and the critical-measurement differential},
  pdfkeywords={positroids, Grassmann necklaces, sign regularity, critical varieties, GM-MDS}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Span}{Span}
\DeclareMathOperator{\Meas}{Meas}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sgn}{sgn}

\newcommand{\ep}{\varepsilon}
\newcommand{\Mf}{\mathcal{M}_f}
\newcommand{\PaperDOI}{\href{https://doi.org/10.5281/zenodo.25284796}{\nolinkurl{10.5281/zenodo.25284796}}}
\newcommand{\CLHDOI}{\href{https://doi.org/10.5281/zenodo.25250394}{\nolinkurl{10.5281/zenodo.25250394}}}
\newcommand{\CertDOI}{\href{https://doi.org/10.5281/zenodo.21664478}{\nolinkurl{10.5281/zenodo.21664478}}}

\title{Sign Regularity and Hall Conditions for\\
Grassmann-Necklace Polynomials}
\author{Adam Guetz\thanks{Learned Response Labs. External-review preprint;
the headline results are proof candidates pending human mathematical review.
See ``A note on process'' at the end of this document.}}
\date{December 16, 2026 (v5)\\Preprint DOI: \PaperDOI}

\begin{document}
\maketitle

\begin{abstract}
Fix a loopless bounded affine permutation $f$ of rank $k$ on $[n]$ with Grassmann necklace $(I_r)_{r\in[n]}$. To
strictly increasing real nodes $x_1<\dots<x_n$ attach the $k\times n$ coefficient matrix $C(x)$ whose $r$th column
holds the coefficients of $P_r(X)=\prod_{p\in I_r\setminus\{r\}}(X-x_p)$, the polynomial whose roots are the nodes of
the other labels in the necklace set $I_r$. We show that a maximal minor of $C(x)$ is nonzero exactly when its columns form a
basis of the positroid of $f$, equivalently when the selected root sets satisfy Hall's condition, and that its sign is
then constant throughout the ordered chamber and given explicitly. The support and the sign follow from Galashin's
open-cell theorem for critical varieties \cite{Galashin} through an explicit change of coordinates, $x_p=\tan\theta_p$; an elementary
necklace argument identifies the support with the Hall condition. Over any field and at any distinct nodes, we
determine the span of the polynomials of each nonempty proper cyclic interval. It consists of the multiples of one explicit polynomial having total degree below $k$, and its dimension equals the rank of the interval. These interval ranks persist when the real nodes are reordered, although the full matroid can
change. Hall's condition alone, without the necklace structure, does not give nonvanishing at ordered real nodes.
A logically independent final part concerns the differential of Galashin's measurement map. After correcting
a chart and gauge ambiguity, we record that at every real admissible tuple, collisions included, its kernel is exactly
the span of the component shifts; this is a corollary of two results of a companion preprint \cite{GuetzGradient}
that are pending external review.
\end{abstract}

\section{Introduction}\label{sec:intro}

Fix a loopless bounded affine permutation $f$ of rank $k$ on $[n]$ and nodes $x_1,\dots,x_n$. To each label $r$
attach the polynomial $P_r$ whose roots are the nodes of the other labels of the necklace set $I_r$ (defined below).
The coefficient vectors of $P_1,\dots,P_n$ represent a matroid on $[n]$. Which parts of this matroid survive if the
nodes are reordered? The answer has three parts, stated together below and derived in
Sections~\ref{sec:setup}--\ref{sec:bridge}. At strictly increasing real nodes the matroid is the positroid of $f$, and
every nonzero maximal minor has a sign that does not depend on the nodes (Corollaries~\ref{thm:main}
and~\ref{thm:hall}). At pairwise distinct nodes, in any order and over any field, the polynomials of a nonempty proper cyclic interval span exactly those multiples of one explicit polynomial that have degree below $k$, so every cyclic interval keeps its rank
(Proposition~\ref{prop:interval}). The rest of the matroid can change (Example~\ref{ex:unordered}).
Appendix~\ref{sec:l1}, logically independent of the rest, treats the differential of Galashin's critical measurement
map.

\subsection*{Grassmann-necklace coefficient matrices}
Let $f$ be a loopless bounded affine permutation of rank $k$ on $[n]$ in the sense of
\cite[\S2.1, Def.~2.1]{Galashin} --- the notion introduced by Knutson--Lam--Speyer
\cite{KnutsonLamSpeyer}, equivalent to Postnikov's decorated permutations
\cite[Def.~13.3, Thm.~17.1]{Postnikov} --- and
let $(I_r)_{r\in[n]}$ be its Grassmann necklace, with $J_r:=I_r\setminus\{r\}$, so $|J_r|=k-1$ and
$r\notin J_r$ (we follow Galashin's conventions \cite[\S1.5]{Galashin}). To a tuple of strict ordered
real nodes $x_1<\dots<x_n$ we associate the polynomials
\[
   P_r(X)=\prod_{p\in J_r}(X-x_p)\in W:=\{\text{polynomials of degree}\le k-1\},\qquad \dim W=k,
\]
and the $k\times n$ \emph{coefficient matrix} $C(x)$ whose $r$th column is the coordinate vector of
$P_r$ in the monomial basis $1,X,\dots,X^{k-1}$. Its maximal minors are the $\binom{n}{k}$ Pl\"ucker
coordinates $\Delta_Q(C(x))$, $Q\in\binom{[n]}{k}$.

For $\theta_p=\arctan x_p$, let $H(\theta)$ be the Fourier-coefficient matrix of the curve
$\gamma_{f,\theta}$ of \cite[Def.~1.15, eq.~(1.6)]{Galashin}; by \cite[Thm.~1.17]{Galashin} its row span is
the critical measurement $\Meas_f(\theta)$. Section~\ref{sec:bridge} derives
\[
   H(\theta)=C(x)D(\theta)
\]
for an invertible diagonal matrix $D(\theta)$. (In the circle coordinate, and up to a change of basis,
this Fourier matrix is Galashin's own matrix of elementary symmetric functions of the parameters
\cite[\S6.2]{Galashin}.)  Thus the maximal minors of $C(x)$ have, up to the
explicit column factors in $D(\theta)$, the same support as the Pl\"ucker coordinates of
$\Meas_f(\theta)$.  That support is governed by the \emph{positroid} $\Mf$ of $f$: the matroid on $[n]$
whose bases are the $k$-subsets $B$ satisfying the Gale/necklace inequalities against $(I_r)$
\cite{Postnikov,Oh}.

\subsection*{The statements}
The result splits into two statements with different external inputs, and we keep them apart
deliberately. The first --- the sign-regularity statement itself --- is a corollary of Galashin's
Theorem~1.17. The second identifies the resulting support combinatorially, by an elementary argument with
the necklace; no coding theory is used.

\begin{corollary}[{of \cite[Thm.~1.17]{Galashin}}: positroid support and ordered-real sign regularity]\label{thm:main}
Let $f$ be loopless of rank $k$ on $[n]$ with Grassmann necklace $(I_r)$, $J_r=I_r\setminus\{r\}$. For
\emph{every} strict ordered real tuple $x_1<\dots<x_n$ and every $Q\in\binom{[n]}{k}$,
\[
   \Delta_Q\bigl(C(x)\bigr)\neq 0 \quad\Longleftrightarrow\quad Q\ \text{is a basis of the positroid }\Mf,
\]
and for such $Q$ the sign of $\Delta_Q(C(x))$ is independent of the tuple: with the rows of $C(x)$
indexed by the increasing powers $1,X,\dots,X^{k-1}$, $\sgn\Delta_Q(C(x))=\prod_{r\in Q}\ep_r$, where
$\ep_r\in\{\pm1\}$ is Galashin's sign \textup{(\S\ref{sec:setup})}. Thus each maximal minor is either identically zero or \emph{sign-definite}
on the whole ordered chamber.
\end{corollary}

\begin{corollary}[{of Corollary~\ref{thm:main}}: Hall identification of the support]\label{thm:hall}
Under the same hypotheses, $Q$ is a basis of $\Mf$ if and only if $Q$ is Hall-valid
\textup{(Definition~\ref{def:hall})}. Consequently the nonzero maximal minors of $C(x)$ are exactly those
indexed by the Hall-valid selections.
\end{corollary}

Equivalently, the family of deleted-minor determinants built from the necklace-source polynomials is
\emph{ordered-real sign-regular}.\footnote{We use this phrase in the literal sense that \emph{each}
maximal minor keeps a fixed sign (or is identically zero) throughout the ordered chamber
$x_1<\dots<x_n$. This is a per-minor statement, and differs from the classical notion of a
\emph{sign-regular} matrix, where all minors of a common order are required to share one sign.} This is
uniform in the rank $k$: the proof does not depend on $k$
beyond the standing conventions. Two features are worth emphasizing.

First, the matroid is \emph{constant across the whole ordered chamber} --- no strict ordered tuple lands
on a degeneration where an extra minor vanishes; in Galashin's terms, every ordered tuple is measured into
the same open cell. This is what upgrades ``nonzero for generic $x$''
(which is all that GM-MDS gives on its own) to ``nonzero and sign-definite for \emph{every} ordered
$x$''. Second, the \emph{source} (necklace) structure of the root sets is essential and not cosmetic:
for arbitrary Hall-nonzero root sets the analogous determinant is sign-\emph{indefinite} on the ordered
chamber (\S\ref{sec:necessity}).

Reordering the nodes keeps part of this structure. A \emph{cyclic interval} is a set $[a,b]=\{a,a+1,\dots,b\}$ of
consecutive labels mod $n$; we write $<_a$ for the order $a<_a a+1<_a\dots<_a a-1$ and $r(A)$ for the rank of $A$ in
$\Mf$. Write $W_{<m}\subseteq W$ for the polynomials of degree less than $m$.

\begin{proposition}[the polynomials of a cyclic interval]\label{prop:interval}
Let $\mathbb K$ be a field, let $x_1,\dots,x_n\in\mathbb K$ be pairwise distinct (in any order), and form
$P_r$ and $W$ over $\mathbb K$ as in \S\ref{sec:setup}. Let $A=[a,b]$ be a cyclic interval with
$\emptyset\ne A\ne[n]$, let $B=[n]\setminus A=[b+1,a-1]$, and put
\[
   D_A(X)=\prod_{p\in I_a\setminus A}(X-x_p),\qquad D_B(X)=\prod_{p\in I_{b+1}\setminus B}(X-x_p),\qquad
   U_A=\operatorname{span}\{P_r:r\in A\}.
\]
Then
\[
   U_A=D_A\cdot W_{<r(A)}\qquad\text{and}\qquad U_A\cap U_B=D_AD_B\cdot W_{<\lambda(A)},\qquad
   \lambda(A)=r(A)+r(B)-k .
\]
In particular every cyclic interval has the same rank in the column matroid of $C(x)$ as in $\Mf$.
\end{proposition}

The proposition uses neither Galashin's theorem nor the ordering (\S\ref{sec:interval}). What the ordering adds, by
Corollary~\ref{thm:main}, is the rest of the matroid and the signs, and it is needed:

\begin{example}[distinct nodes out of order]\label{ex:unordered}
Take the top cell of $\Gr(3,6)$, $\bar f(r)=r+3$, so $J_r=\{r+1,r+2\}$ (mod $6$) and $\Mf$ is the uniform
matroid, and take the distinct nodes $x=(1,6,2,5,3,4)$, not in increasing order. Then
\[
   P_6=X^2-7X+6,\qquad P_2=X^2-7X+10,\qquad P_4=X^2-7X+12
\]
span a space of dimension $2$, so the basis $\{2,4,6\}$ of $\Mf$ is lost, while every cyclic interval keeps
its rank by Proposition~\ref{prop:interval}. Example~\ref{ex:counter} below relaxes the necklace and keeps
the ordering; this example keeps the necklace and relaxes the ordering.
\end{example}

\subsection*{Sources, and what is added}\label{rem:source}
The main statements are corollaries, labelled with their sources. The aim of this paper is to make two
correspondences explicit: Galashin's boundary measurement formula read as a statement about the signs of coefficient
determinants, and the gradient structure of a companion preprint read as the differential of the critical measurement
map. Corollary~\ref{thm:main} is Galashin's boundary measurement formula for critical varieties
\cite[Thm.~1.17]{Galashin} read in the real coordinate $x=\tan\theta$; the constancy of the support and of the signs on
the open cell is his. What is added is the dictionary --- the elementary identity~\eqref{eq:HCD}, the
factorization~\eqref{eq:factor} and Lemma~\ref{lem:admissible}, which together carry the whole ordered chamber into the
domain of that theorem --- and the explicit sign $\prod_{r\in Q}\ep_r$. Its external inputs are
\cite[Thm.~1.17, Def.~1.6/1.8/1.16, Prop.~4.2, \S1.5]{Galashin}.

Corollary~\ref{thm:hall} adds only Oh's Gale description of the bases of $\Mf$ \cite[Thm.~6]{Oh}: a $k$-subset that
is not a basis has a Hall defect on its intersection with a single cyclic interval. One direction is the common-root
count; the other combines Oh's description with Lemma~\ref{lem:persist}, by which the labels of $I_a$ outside a cyclic
interval starting at $a$ stay in the necklace along it. We have not found this identification stated in the
literature. The Hall condition is the support condition of the GM-MDS theorem \cite[Conj.~1.3 and Thm.~1.7]{Lovett}
(conjectured by Dau, Song and Yuen \cite{DauSongYuen}; see also \cite{YildizHassibi}), which for Hall-valid root sets
gives nonvanishing at generic nodes; for necklace root sets Corollary~\ref{thm:hall} reaches the same support without
it, and Corollary~\ref{thm:main} gives nonvanishing, with a fixed sign, at every ordered tuple. No coding-theoretic
input is used. Proposition~\ref{prop:interval} rests on the same lemma and a triangular evaluation. None of these three
statements uses the companion paper, and the arguments are uniform in $k$.

Example~\ref{ex:counter} gives an exact Hall-valid family outside the necklace setting whose determinant vanishes at one
strict ordered tuple and changes sign on the ordered chamber, showing that Hall-validity alone is not enough;
Remark~\ref{rem:counter-scope} shows that the elementary necklace constraint $r\notin J_r$ does not repair this.

Appendix~\ref{sec:l1} corrects the chart and gauge in the differential of Galashin's critical measurement map.
Corollary~\ref{thm:l1} there, pointwise local immersion at every real admissible tuple including collisions, follows from
the gradient identity and Hessian-kernel computation of the companion preprint \cite{GuetzGradient}, which are pending
external review, by differentiating once. What the appendix adds is the check that the differentiation is legitimate at
a collision: the intrinsic map is regular there by \cite[Prop.~5.1]{Galashin} and takes its values in the open cell,
and no coefficient frame is used. Conjecture~4.3 of \cite{Galashin} asserts that $\Meas_f$ is a homeomorphism onto the
open critical variety $\mathrm{Crit}_f^{>0}$; the companion preprint \cite{GuetzGradient} presents a proof candidate for
this, for every loopless $f$, by the convex-gradient route (external review pending).

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, node distance=6mm and 7mm,
  box/.style={draw, rounded corners=2pt, inner sep=4pt, align=center},
  lab/.style={font=\footnotesize, align=center}]
 \node[box] (N) {$(I_r)_{r\in[n]}$\\[1pt]{\footnotesize necklace}};
 \node[box, right=of N] (P) {$P_r(X)=\prod_{p\in J_r}(X-x_p)$\\[1pt]{\footnotesize roots: the rest of $I_r$}};
 \node[box, right=of P] (C) {$C(x)$\\[1pt]{\footnotesize coefficients}};
 \node[box, below=10mm of P] (M) {$\Meas_f(\theta)\in\Pi_f^{>0}$, the row span of $H(\theta)$};
 \node[box, below=8mm of M] (C1) {Corollary~\ref{thm:main}: $\Delta_Q(C(x))\neq0\iff Q$ is a basis of $\Mf$,\\ with sign $\prod_{r\in Q}\ep_r$ on the whole chamber $x_1<\dots<x_n$};
 \node[box, below=8mm of C1] (C2) {Corollary~\ref{thm:hall}: $Q$ is a basis of $\Mf\iff Q$ is Hall-valid};
 \draw[->] (N) -- (P);
 \draw[->] (P) -- (C);
 \draw[->] (C.south) |- node[lab, right, pos=0.3] {$x_p=\tan\theta_p$, $H(\theta)=C(x)D(\theta)$\\ \cite[Thm.~1.17; Def.~1.8, Prop.~4.2]{Galashin}} (M.east);
 \draw[->] (M) -- (C1);
 \draw[->] (C1) -- node[lab, right] {necklace argument with Oh\textquoteright s Gale description \cite[Thm.~6]{Oh}} (C2);
\end{tikzpicture}
\caption{The dependency split in the sign-regularity corollary. Galashin's open-cell theorem, read through the elementary Vieta/Fourier factorization, gives positroid support and fixed sign on the whole ordered chamber. An elementary argument with the necklace identifies that support with the Hall-valid selections, the support condition of GM--MDS, which is not used.}
\label{fig:nsr-bridge}
\end{figure}
\section{Setup}\label{sec:setup}

\subsection{Grassmann necklaces and the positroid}
We use the necklace conventions of \cite[\S1.5]{Galashin} (equivalently \cite{Postnikov,Oh}). For a
loopless bounded affine permutation $f$ of rank $k$ on $[n]$, the Grassmann necklace $(I_r)_{r\in[n]}$ is
a sequence of $k$-subsets with $I_{r+1}=(I_r\setminus\{r\})\cup\{f(r)\}$ (indices mod $n$), and
$J_r:=I_r\setminus\{r\}$ has size $k-1$ with $r\notin J_r$. Following \cite[(1.5)]{Galashin} put
\[
   \ep_r:=(-1)^{\#\{p\in[n]\,:\,\bar f(p)\le p< r\}}\in\{\pm1\}.
\]
The positroid $\Mf$ is the matroid on $[n]$ whose bases are the $k$-subsets $B$ that are
$\ge$ each $I_r$ in the shifted cyclic (Gale) order based at $r$, for all $r$ \cite{Postnikov,Oh}. All
Pl\"ucker coordinates of a point of the open positive cell $\Pi_f^{>0}\subseteq\Gr_{\ge0}(k,n)$ indexed
by a basis of $\Mf$ are strictly positive, and all others vanish.

\subsection{The coefficient matrix and the moment curve}
Let $W$ be the space of real polynomials of degree $\le k-1$, with monomial basis $1,X,\dots,X^{k-1}$,
and let $C(x)$ be the $k\times n$ matrix whose column $r$ is the coordinate vector of $P_r$. The dual
space $W^*$ contains the \emph{moment / rational normal curve} $v(x):=(1,x,\dots,x^{k-1})$, and
$P_r(x)=\langle P_r,v(x)\rangle$. Because $k-1$ distinct points $v(x_p)$ span a hyperplane of $W^*$, the
line $[P_r]\in\mathbb P(W)$ is the point dual to $\mathrm{span}\{v(x_p):p\in J_r\}$. In particular
$\Delta_Q(C(x))$ is a polynomial in $x_1,\dots,x_n$; its vanishing loci are what
Corollary~\ref{thm:main} controls.

\begin{definition}[Hall-valid selections]\label{def:hall}
A selection $Q\in\binom{[n]}{k}$ is \emph{Hall-valid} (for the necklace $(J_r)$) if
\[
   |T|+\Bigl|\bigcap_{r\in T}J_r\Bigr|\ \le\ k \qquad\text{for every nonempty }T\subseteq Q.
\]
\end{definition}
This is the MDS condition of Dau, Song and Yuen \cite{DauSongYuen}, the support condition of the GM-MDS
theorem \cite{Lovett,YildizHassibi}, for the root sets $(J_r)_{r\in Q}$: it fails exactly when some sub-collection of the $P_r$, $r\in T$, is forced to be
linearly dependent by sharing too many common roots.

Cyclic intervals, the orders $<_a$ and the ranks $r(A)$ are as in Section~\ref{sec:intro}.

\begin{lemma}[forced roots on a cyclic interval]\label{lem:persist}
Let $A=[a,b]$ be a cyclic interval with $\emptyset\ne A\ne[n]$. Then $I_a\setminus A\subseteq J_r$ for every
$r\in A$, and $|I_a\cap A|=r(A)$.
\end{lemma}
\begin{proof}
Passing from $I_r$ to $I_{r+1}$ removes only the label $r$. Stepping from $a$ to $r\in A$ therefore removes
only labels of $[a,r-1]\subseteq A$, so every $p\in I_a\setminus A$ lies in $I_r$; since $p\notin A$ and
$r\in A$, $p\ne r$, so $p\in J_r$. For the rank: $I_a$ is the lexicographically minimal basis of $\Mf$ in
the order $<_a$ \cite[Lem.~16.3]{Postnikov}, that is, the basis built greedily along $<_a$, and a greedy
basis meets every initial segment of the order in a maximal independent subset of that segment. The
initial segments of $<_a$ are the cyclic intervals starting at $a$.
\end{proof}

\section{The dictionary, and proofs of Corollaries~\ref{thm:main} and~\ref{thm:hall} and Proposition~\ref{prop:interval}}\label{sec:bridge}

\subsection{From Vieta coefficients to Galashin's curve}
Galashin's curve is $\gamma_r(t)=\ep_r\prod_{p\in J_r}\sin(t-\theta_p)$
(\cite[Def.~1.15, eq.~(1.6)]{Galashin}). Substitute $x_p=\tan\theta_p$ with
$\theta_p\in(-\tfrac\pi2,\tfrac\pi2)$; the elementary identity
\[
   \sin(t-\theta_p)=\cos\theta_p\,\cos t\,(\tan t-x_p)
\]
gives, with $X=\tan t$ and $d:=k-1$,
\begin{equation}\label{eq:HCD}
   \gamma_r(t)=\ep_r\Bigl(\textstyle\prod_{p\in J_r}\cos\theta_p\Bigr)\,(\cos t)^{d}\,P_r(\tan t)
             =\ep_r\Bigl(\textstyle\prod_{p\in J_r}\cos\theta_p\Bigr)\sum_{j=0}^{d}c_{j,r}\,(\sin t)^{j}(\cos t)^{d-j},
\end{equation}
where $c_{j,r}$ are the coefficients of $P_r$. The $d+1=k$ functions $(\sin t)^j(\cos t)^{d-j}$ are
linearly independent (divide by $(\cos t)^d$ to get $1,\tan t,\dots,\tan^d t$), so in that common basis
the Fourier-coefficient matrix of $(\gamma_r)$ is
\begin{equation}\label{eq:factor}
   H(\theta)=C(x)\,D(\theta),\qquad D(\theta)=\operatorname{diag}\Bigl(\ep_r\textstyle\prod_{p\in J_r}\cos\theta_p\Bigr)_{r\in[n]}.
\end{equation}
Every cosine is positive on $(-\tfrac\pi2,\tfrac\pi2)$, so $D(\theta)$ is invertible; $C(x)$ and
$H(\theta)$ therefore have the \emph{same column matroid}, and $\Delta_Q(H(\theta))=\Delta_Q(C(x))\prod_{r\in
Q}\bigl(\ep_r\prod_{p\in J_r}\cos\theta_p\bigr)$, where the scalar factor has sign $\prod_{r\in Q}\ep_r$ and
strictly positive absolute value $\prod_{r\in Q}\prod_{p\in J_r}\cos\theta_p$.

The Fourier matrix itself is Galashin's: in the circle coordinate $t_p=e^{i\theta_p}$ and the exponential
basis he writes its entries, up to column scales and signs, as elementary symmetric functions of the
$t_q^2$, $q\in J_r$, and shows that its rows form a basis of the measured point
\cite[\S6.2, Prop.~6.8]{Galashin}. The factorization~\eqref{eq:factor} is that description after a change
of basis of the trigonometric polynomials and the real change of coordinate $x_p=\tan\theta_p$, in which
the nodes are ordered on the real line and the signs can be read off.

\subsection{Every ordered tuple is generic \texorpdfstring{$f$}{f}-admissible}
\begin{lemma}\label{lem:admissible}
For every strict ordered real tuple $x_1<\dots<x_n$, the angles $\theta_p=\arctan(x_p)$ form a generic
$f$-admissible tuple in the sense of \cite[Def.~1.6, Def.~1.16]{Galashin}, for \emph{every} loopless $f$.
\end{lemma}
\begin{proof}
The $\theta_p$ are distinct and all lie in the open interval $(-\tfrac\pi2,\tfrac\pi2)$ of length $\pi$;
distinct points of an interval of length $\pi$ are pairwise noncongruent modulo $\pi$, which is
genericity (\cite[Def.~1.16]{Galashin}). For admissibility (\cite[Def.~1.6]{Galashin}) it suffices that
$\theta_p<\theta_q<\theta_p+\pi$ whenever $p<q$ form an $f$-crossing; but $p<q\Rightarrow x_p<x_q
\Rightarrow\theta_p<\theta_q$, and $\theta_q<\tfrac\pi2<\theta_p+\pi$ since $\theta_p>-\tfrac\pi2$. Both
hold for \emph{all} $p<q$, a fortiori for crossings.
\end{proof}

\subsection{Positroid support and the proof}
\begin{proof}[Proof of Corollary~\ref{thm:main}]
By Lemma~\ref{lem:admissible} and \cite[Thm.~1.17]{Galashin}, for every ordered tuple the span
$\Span(\gamma_{f,\theta})$ has dimension $k$ and equals $\Meas_f(\theta)$, a point of
$\Gr_{\ge0}(k,n)$; by \cite[Def.~1.8 and Prop.~4.2]{Galashin} this point lies in the \emph{open}
positive positroid cell $\Pi_f^{>0}$. On the open cell the matroid is exactly $\Mf$: the Pl\"ucker
coordinate $\Delta_Q$ is strictly positive when $Q$ is a basis of $\Mf$ and zero otherwise
\cite[eq.~(2.6)]{Galashin}. By~\eqref{eq:factor} the column matroid
of $C(x)$ equals that of $H(\theta)=\Meas_f(\theta)$, namely $\Mf$; hence for \emph{every} ordered tuple
\begin{equation}\label{eq:support}
   \Delta_Q(C(x))\neq0\iff Q\text{ is a basis of }\Mf.
\end{equation}
Because this holds at every ordered $x$ with a fixed matroid, each $\Delta_Q(C(x))$ is either identically
nonvanishing (basis) or identically zero (non-basis) on the connected chamber; the nonzero ones therefore
have a constant sign there. The rows of $H(\theta)$ are a basis of a point of $\Pi_f^{>0}$, so its nonzero
maximal minors share one sign $\sigma(x)$, and by the scalar factor after~\eqref{eq:factor},
$\sgn\Delta_Q(C(x))=\sigma(x)\prod_{r\in Q}\ep_r$ for every basis $Q$.

It remains to see that $\sigma(x)=+1$, which we check on the basis $I_1=\{s_1<\dots<s_k\}$. Let $V$ be the
Vandermonde matrix with rows $(1,x_{s_i},\dots,x_{s_i}^{k-1})$, so that $\det V=\prod_{i<i'}(x_{s_{i'}}-x_{s_i})>0$
and $V\,C(x)[:,I_1]=\bigl(P_{s_j}(x_{s_i})\bigr)_{i,j}$. For $i>j$, Lemma~\ref{lem:persist} with $A=[1,s_j]$
gives $s_i\in J_{s_j}$, so this matrix is upper triangular, with diagonal entries
$P_s(x_s)=\prod_{p\in J_s}(x_s-x_p)$, $s\in I_1$. The sign of $P_s(x_s)$ is $(-1)^{k-1-m_s}$, where $m_s$ is the
number of labels of $J_s$ below $s$. Passing from $I_r$ to $I_{r+1}$ removes $r$ and adds $f(r)$ mod $n$; a label
$q<s$ is removed at step $q$ and can return only at a step $r\in[q,s-1]$ with $f(r)=q+n$, that is, with
$\bar f(r)=q\le r$. So the labels of $J_s$ below $s$ are the $\bar f(r)$ with $r<s$ and $\bar f(r)\le r$, and
$(-1)^{m_s}=\ep_s$. Hence $\sgn\Delta_{I_1}(C(x))=\prod_{s\in I_1}(-1)^{k-1}\ep_s=\prod_{s\in I_1}\ep_s$, as
$k(k-1)$ is even, and $\sigma(x)=+1$. An exhaustive exact check over all loopless $f$ with $n\le7$, at three
ordered integer tuples for each $n$, agrees: every basis minor has the sign $\prod_{r\in Q}\ep_r$ and every
other minor vanishes.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:hall}]
If $Q$ has a Hall defect
$|T|+|\bigcap_{r\in T}J_r|>k$ for some $T\subseteq Q$, then the $|T|$ polynomials $\{P_r:r\in T\}$ all lie
in the space of degree-$\le k-1$ polynomials divisible by $\prod_{p\in\bigcap_{r\in T}J_r}(X-x_p)$, of
dimension $k-|\bigcap J_r|<|T|$; they are dependent, so $\Delta_Q(C(x))\equiv0$ and, by~\eqref{eq:support},
$Q$ is not a basis. This direction is elementary and uses no external input.

Conversely, suppose $Q$ is not a basis. By Oh's theorem \cite[Thm.~6]{Oh} there is a label $a$ with
$Q\not\ge_a I_a$ in the Gale order based at $a$: writing $Q=\{q_1<_a\dots<_a q_k\}$ and
$I_a=\{s_1<_a\dots<_a s_k\}$, some $i$ has $q_i<_a s_i$. Let $A=[a,q_i]$. Then $|Q\cap A|\ge i$ and
$|I_a\cap A|\le i-1$; in particular $A\ne[n]$. Put $T=Q\cap A\ne\emptyset$. By Lemma~\ref{lem:persist}
every $J_r$ with $r\in T$ contains $I_a\setminus A$, which has $k-|I_a\cap A|\ge k-i+1$ elements, so
\[
   |T|+\Bigl|\bigcap_{r\in T}J_r\Bigr|\ \ge\ i+(k-i+1)\ >\ k,
\]
a Hall defect. Hence Hall-valid $\iff$ basis of $\Mf$, which with~\eqref{eq:support} is the assertion.
\end{proof}

\subsection{The polynomials of a cyclic interval}\label{sec:interval}
The proof of Corollary~\ref{thm:hall} shows a little more: every $k$-subset that is not a basis has a Hall defect on its
intersection with one cyclic interval. The same lemma gives Proposition~\ref{prop:interval}, on the spans of the
polynomials indexed by a cyclic interval.

\begin{proof}[Proof of Proposition~\ref{prop:interval}]
Write $I_a\cap A=\{s_1<_a\dots<_a s_m\}$, so $m=r(A)$ by Lemma~\ref{lem:persist}. For $i>j$ the label
$s_i$ is not removed on the way from $a$ to $s_j$, so $s_i\in J_{s_j}$ (as in the proof of
Lemma~\ref{lem:persist}) and $P_{s_j}(x_{s_i})=0$; and $P_{s_i}(x_{s_i})=\prod_{p\in J_{s_i}}(x_{s_i}-x_p)\ne0$
because $s_i\notin J_{s_i}$ and the nodes are distinct. The matrix $\bigl(P_{s_j}(x_{s_i})\bigr)_{i,j}$ is
therefore triangular with nonzero diagonal, so $P_{s_1},\dots,P_{s_m}$ are independent and
$\dim U_A\ge r(A)$. By Lemma~\ref{lem:persist} every $P_r$, $r\in A$, is divisible by $D_A$, of degree
$k-r(A)$, so $U_A\subseteq D_A\cdot W_{<r(A)}$, a space of dimension $r(A)$; hence equality. The same
evaluation along all of $I_a$ shows that $P_r$, $r\in I_a$, are $k$ independent polynomials, so the $P_r$
span $W$ and $U_A+U_B=W$. The roots of $D_A$ lie in $B$ and those of $D_B$ in $A$, so the two are coprime,
and $U_A\cap U_B\subseteq D_AD_B\cdot W_{<\lambda(A)}$; its dimension is
$r(A)+r(B)-\dim(U_A+U_B)=\lambda(A)$, so again the inclusion is an equality.
\end{proof}

Thus the polynomials on either side of a cut $A\mid B$ share exactly the multiples of the fixed
polynomial $D_AD_B$ by polynomials of degree less than $\lambda(A)$, where $\lambda(A)$ is the
connectivity of $A$ in $\Mf$; the necklace supplies the fixed factor, and the nodes its roots. The
proposition uses neither Galashin's theorem nor the ordering. Since a point of $\Gr(k,n)$ lies in the open
positroid variety $\Pi_f^\circ$ exactly when its cyclic interval ranks are those of $\Mf$ (equivalently, its
Grassmann necklace is $(I_r)$; \cite{KnutsonLamSpeyer}), the row span of $C(x)$ lies in $\Pi_f^\circ$ at any
distinct complex nodes. Over $\mathbb C$, Galashin's Theorem~6.2 and Proposition~5.1 \cite{Galashin} give the
same membership for the span of his complex curve at nondegenerate parameters; the argument here is
elementary and works over any field. What the ordering adds, by Corollary~\ref{thm:main},
is the rest of the matroid and the signs; Example~\ref{ex:unordered} shows that it is needed.

\section{The Hall condition alone is insufficient}\label{sec:necessity}

Corollary~\ref{thm:hall} identifies the support of $C(x)$ with the Hall-valid selections, but only because
the root sets are the necklace sets $J_r$ of a loopless $f$. Hall-validity by itself does \emph{not}
imply ordered-real nonvanishing, let alone a fixed sign.

\begin{example}\label{ex:counter}
Take $k=3$, $n=6$, and the (non-necklace) root sets $R_1=\{1,6\}$, $R_2=\{2,5\}$, $R_3=\{3,4\}$, each of
size $k-1=2$. The single $3\times3$ coefficient determinant $\det C$ (columns $R_1,R_2,R_3$, in the
monomial basis $1,X,X^2$) is Hall-nonzero, yet it \emph{vanishes} at the strict ordered point $x_i=i$ and
equals $-96$ at $x_i=i^2$. At $x=(1,2,3,4,5,6+e)$ it equals $-2e$, so $e=\pm1/10$ gives values of opposite
sign inside the ordered chamber. Hence there is no fixed-sign / nonvanishing statement for arbitrary
ordered root sets: Hall-nonzero (GM-MDS generic) nonvanishing does not imply ordered-real pointwise
nonvanishing, let alone a fixed sign.
\end{example}

What rescues the necklace case is precisely the positive-positroid support of \S\ref{sec:bridge}: it is a
constant-matroid statement across the whole chamber, available only because the $J_r$ arise from a
loopless $f$ and $\arctan$ maps every ordered tuple into Galashin's open cell (Lemma~\ref{lem:admissible}).
There is no such rigidity for ad hoc root sets, and Example~\ref{ex:counter} exhibits the resulting
sign change.

\begin{remark}[Self-exclusion is not enough]\label{rem:counter-scope}
In Example~\ref{ex:counter} the family $R_1=\{1,6\}$ violates the most elementary necklace constraint
$r\notin J_r$. That constraint does not restore a fixed sign. Reorder the same root sets as
$R_1=\{2,5\}$, $R_2=\{3,4\}$, $R_3=\{1,6\}$: the family is still Hall-valid, and now $r\notin R_r$ for
every $r$. The reordering is a cyclic, hence even, permutation of the columns, so the determinant is the
same polynomial: it equals $-2e$ at $x=(1,2,3,4,5,6+e)$ and changes sign inside the ordered chamber.
Neither Hall-validity nor self-exclusion is therefore enough; Corollary~\ref{thm:main} uses the full
necklace structure of a loopless $f$, through Galashin's open-cell theorem.
\end{remark}

\appendix
\setcounter{theorem}{0}
\renewcommand{\thetheorem}{A.\arabic{theorem}}
\renewcommand{\theHtheorem}{A.\arabic{theorem}}
\section{The differential of the critical measurement map}\label{sec:l1}

This appendix is logically independent of Corollaries~\ref{thm:main} and~\ref{thm:hall}. Its result,
Corollary~\ref{thm:l1}, is that $\Meas_f$ is a local immersion modulo its component-shift gauge at
\emph{every} real $f$-admissible angle tuple, including every admissible collision. Let $G_f^x$ be the crossing graph
of $f$ \cite{Galashin} and $c_f$ the number of its components; a component shift adds a common constant to the angles
of the labels of one component.

\begin{corollary}[{of the companion's gradient identity and Hessian-kernel computation \cite{GuetzGradient}}: pointwise local immersion on every real admissible stratum]\label{thm:l1}
Let $f$ be loopless.  At every real $f$-admissible angle tuple, including every admissible collision,
\[
   \ker d\Meas_f
   =\Span\{\mathbf1_C:C\text{ a component of }G_f^x\}
   \quad\text{in angle velocities},
   \qquad \rank d\Meas_f=n-c_f.
\]
Equivalently, on any finite tan chart, in the node velocities
of~\eqref{eq:gauged-differential},
\[
   \ker d\Meas_f
   =\Span\{(1+x^2)\mathbf1_C:C\text{ a component of }G_f^x\}.
\]
In particular the differential is injective on a gauge slice fixing one angle per component.  The
statement is uniform in $k$ and pointwise, not merely generic or restricted to the strict chamber.
\end{corollary}

The corollary is a consequence of the convex-gradient structure of the companion paper \cite{GuetzGradient}: there
the identity $R_f\circ\Meas_f=\nabla\Psi_f$ is proved on the whole admissible locus, and the Hessian of $\Psi_f$ is
shown to have exactly the component shifts as its kernel, so differentiating the identity once gives the kernel of
$d\Meas_f$ (\S\ref{sec:l1gradient}). Two further points are needed to read that consequence correctly: the gauge in the
coordinate one actually computes in (\S\ref{sec:l1legs}), and the observation that at a collision the differential
must be taken intrinsically, since the ordinary coefficient matrix can drop rank (\S\ref{sec:collision}). Ordinary
coefficient frames at a collision are discussed in \S\ref{sec:frames}, and a closed-form identity in the circle
coordinate in \S\ref{sec:circle}; neither is used in the proof.

\subsection{The gauge in the real chart}\label{sec:l1legs}
Keep the real coordinate $x_p=\tan\theta_p$ and put
\[
   d_r(\theta)=\ep_r\prod_{p\in J_r}\cos\theta_p,
   \qquad H_r(\theta)=d_r(\theta)P_r.
\]
By~\eqref{eq:factor}, the coefficient matrix of the actual Fourier columns is $H(\theta)=C(x)D(\theta)$,
not $C(x)$ itself.  Let $h_p=\dot\theta_p$ and $\delta_p=\dot x_p=(1+x_p^2)h_p$.  Then
\begin{equation}\label{eq:gauged-differential}
 \dot P_r=-\sum_{p\in J_r}\delta_p\frac{P_r}{X-x_p},
 \qquad
 \lambda_r:=\frac{\dot d_r}{d_r}
 =-\sum_{p\in J_r}\frac{x_p\delta_p}{1+x_p^2},
 \qquad
 \dot H_r=d_r(\dot P_r+\lambda_rP_r).
\end{equation}
Since $H(\theta)$ has rank $k$ on the strict chamber, the tangent to
$\Meas_f=\operatorname{rowspan}H(\theta)$ vanishes if and only if there is
one linear operator $T$ on $W$ such that
\begin{equation}\label{eq:gauged-kernel}
   T(P_r)=\dot P_r+\lambda_rP_r\qquad\text{for every }r.
\end{equation}
The equation without $\lambda_r$ is a different, unscaled problem: for example
$\delta_p\equiv1$ always solves it through $T=-d/dX$, although a common translation of the tan nodes is
not a measurement symmetry.  In the actual angle gauge, Galashin's component shifts are
\begin{equation}\label{eq:shift-charts}
   h=\mathbf1_C,\qquad
   \delta=(1+x^2)\mathbf1_C.
\end{equation}
For the global shift, direct substitution in~\eqref{eq:gauged-kernel} gives the common operator
\[
   T_mF=mXF-(1+X^2)F',\qquad m=k-1,
\]
whose apparent degree-$(m+1)$ term cancels.  Componentwise shifts are precisely the gauge directions of
Galashin's source chamber \cite[eq.~(4.3)]{Galashin}.

\begin{remark}[relation to Corollary~\ref{thm:main}]\label{rem:dleg}
Corollary~\ref{thm:main} guarantees that every maximal minor of $C(x)$ indexed by a basis of $\Mf$ is
nonzero and sign-definite throughout the ordered chamber, uniformly in $k$. That is exactly the input an
elimination argument in the $x$-coordinates would need in order to solve~\eqref{eq:gauged-kernel} minor by
minor. We do not pursue that route: the companion's gradient identity, differentiated in
\S\ref{sec:l1gradient}, reaches the same conclusion in one step, uniformly in $k$, and additionally covers
the collision strata, where the ordered chamber hypothesis is unavailable. Corollary~\ref{thm:main} is
therefore recorded as a separate reading of Galashin's theorem, not as a lemma consumed below.
\end{remark}

\subsection{The intrinsic differential at an admissible collision}\label{sec:collision}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, node distance=6mm,
  box/.style={draw, rounded corners=2pt, inner sep=4pt, align=center},
  lab/.style={font=\footnotesize, align=center}]
 \node[box] (T) {admissible collision: $\theta_p=\theta_q$, with $\{p,q\}$ not a crossing edge};
 \node[box, dashed, below left=9mm and -22mm of T] (L1) {coefficient frame $H(\theta)$};
 \node[box, dashed, below=of L1] (L2) {may lose rank:\\ no longer a local chart};
 \node[box, below right=9mm and -22mm of T] (R1) {$\Meas_f$ is regular \cite[Prop.~5.1]{Galashin}};
 \node[box, below=of R1] (R2) {$\Meas_f(\theta)\in\Pi_f^{>0}$ \cite[Def.~1.8, Prop.~4.2]{Galashin}};
 \node[box, below=of R2] (R3) {differentiate the gradient identity\\ $R_f\circ\Meas_f=G_f$ \cite{GuetzGradient}};
 \node[box, anchor=north] (K) at ([yshift=-8mm]R3.south -| T) {at every real admissible tuple:\\ $\ker d\Meas_f=\Span\{\mathbf 1_C: C\text{ a component of }G_f^x\}$,\quad $\rank d\Meas_f=n-c_f$};
 \draw[->, dashed] (T) -- (L1);
 \draw[->, dashed] (L1) -- (L2);
 \draw[->] (T) -- (R1);
 \draw[->] (R1) -- (R2);
 \draw[->] (R2) -- (R3);
 \draw[->] (R3) -- node[lab, right] {Hessian kernel \cite{GuetzGradient}} (R3 |- K.north);
\end{tikzpicture}
\caption{Why the collision argument is intrinsic. At a collision the ordinary coefficient frame can lose rank, and then it no longer defines a local chart of the Grassmannian. Galashin's regular measurement map, whose values at real admissible tuples lie in the open positroid cell, keeps the logarithmic necklace observable valid, so the companion's gradient identity computes the true differential and its component-shift kernel.}
\label{fig:nsr-collision}
\end{figure}

An $f$-admissible tuple may have $\theta_p=\theta_q$ for a \emph{noncrossing} pair $\{p,q\}$. Such tuples
are not generic in the sense of \cite[Def.~1.16]{Galashin}, and they are where the coefficient chart of
\S\ref{sec:l1legs} can fail. At an admissible collision the Fourier coefficient matrix $H(\theta)$ of
\eqref{eq:factor} \emph{can lose rank}. It continues to represent the measurement on the
$f$-nondegenerate locus \cite[Def.~6.1, Cor.~6.3]{Galashin}; at the $f$-degenerate tuples the span of the
curve has dimension less than $k$, as Galashin notes at the start of \cite[\S6.3]{Galashin}. For
example, take $\bar f=(3,1,5,2,4)$ of rank $3$ and $x=(0,1,2,2,4)$. The only colliding pair, $\{3,4\}$, is
an alignment \cite[\S2.1, Fig.~5]{Galashin}, so the tuple is admissible and $f$-nondegenerate. The
minor $\Delta_{124}(C(x))=-4$, so $H(\theta)=C(x)D(\theta)$ has rank three and its row span is the
measurement. The column scaling $D(\theta)$ preserves rank but not, in general, the row span: here
$\Delta_{125}(C(x))=2$, whereas $\Delta_{124}(H(\theta))$ and $\Delta_{125}(H(\theta))$ are both positive,
and the rows of $C(x)$ and $H(\theta)$ together span a space of dimension five. Remark~\ref{rem:collapsed-frame} gives a collision at which the frame loses rank. To cover all admissible tuples at once, we differentiate the
regular measurement map itself. Its existence is already part of Galashin's construction, and no
coefficient chart is used.

Galashin's map is defined on a gauge slice, so we first normalize. For each component $C$ of the crossing graph
$G_f^x$ fix an anchor label $\mathrm{anchor}(C)\in C$. An ambient angle tuple $\theta$ is
sent to the slice point
\[
   t_p=e^{i(\theta_p-\theta_{\mathrm{anchor}(C)})},\qquad p\in C,
\]
which differs from $(e^{i\theta_p})_p$ by a component shift. The map $\theta\mapsto t$ is smooth, constant
exactly along component shifts, and carries admissible tuples to admissible tuples, since admissibility
constrains only crossing pairs, which lie in one component. Since $\Meas_f$ is invariant under component shifts
\cite[discussion immediately before (4.3)]{Galashin}, the measurement of $\theta$ is the measurement of $t$; if the normalized
coordinate of \cite[eq.~(5.2)]{Galashin} is a different label of $C$, the two normalizations differ by a
component shift.

\begin{proposition}[{\cite[Prop.~5.1]{Galashin}}]\label{prop:regular-meas}
There is a unique \emph{regular} map $\Meas_f\colon\Theta_f^{\circ}\to\Pi_f^{\circ}$ with
$\Meas_f(t)=\Meas_G(\mathrm{wt}_t)$ in $\Gr(k,n)$ for every $G\in\mathcal G_{\mathrm{red}}(f)$ and every
$t\in\Theta_f^{\circ}$ at which $\Meas_G$ is defined.
\end{proposition}

Here $\Theta_f^{\circ}$ is the gauge-fixed admissible locus of \cite[eq.~(5.2)]{Galashin}, one coordinate
normalized per crossing component. Proposition~\ref{prop:regular-meas} is exactly what is missing from
\S\ref{sec:l1legs}: $\Meas_f$ is regular on all of $\Theta_f^{\circ}$, collisions included, so, composed with
the normalization above, $d(\Meas_f)_\theta$ exists at every admissible ambient tuple as a map on ambient
velocities, without any choice of coefficient frame.
Combined with the gauge invariance of $\Meas_f$ under component shifts, injectivity of that differential
on $\Theta_f^{\circ}$ is equivalent to the kernel statement of Corollary~\ref{thm:l1}.

Open-cell membership at a collision does not need Theorem~\ref{thm:confluent}. At a real admissible
tuple, collisions included, every interior edge weight of a reduced graph is strictly positive
\cite[Prop.~4.2]{Galashin}, so $\Meas_f(\theta)$ is a boundary measurement with positive weights and lies
in the \emph{open} positive cell $\Pi_f^{>0}$, as the definition of the critical cell records
\cite[Def.~1.8]{Galashin}; by \cite[Lem.~5.13]{Galashin} it is the value at $t_p=e^{i\theta_p}$ of the map
of Proposition~\ref{prop:regular-meas}, whose target is the open positroid variety $\Pi_f^{\circ}$, on
which every necklace Pl\"ucker coordinate is nonzero \cite[eq.~(2.4)]{Galashin}. This is what keeps the
observable $R_f$ of \S\ref{sec:l1gradient} smooth there. Galashin's confluent basis theorem
(Theorem~\ref{thm:confluent} in \S\ref{sec:frames}) supplies the value of $\Meas_f$ at the collision, which need not equal
the row span of $H(\theta)$; it serves only Remark~\ref{rem:collapsed-frame}, as the comparison chart for the finite
checks.

\subsection{Pointwise all-admissible rigidity from the gradient spine}\label{sec:l1gradient}
We now use the companion convex-gradient analysis \cite{GuetzGradient}; the three facts below are its
results, restated.  Its observable is constructed
from the regular left twist, nonzero necklace Pl\"ucker coordinates, logarithms of their absolute values,
and fixed linear differences.  For the directed crossing graph let $B$ be its vertex--edge incidence
matrix and let
$\alpha_e=\theta_q-\theta_p\in(0,\pi)$ for $e=(p,q)$, with the usual affine lift across the cut.  There is
a smooth observable $R_f$ on the open positroid cell such that
\begin{equation}\label{eq:gradient-observable}
 R_f\circ\Meas_f=G_f,\qquad
 dG_f=B\operatorname{diag}(\cot\alpha_e)B^{\mathsf T}.
\end{equation}
Moreover, the directed crossing edges partition into edge-disjoint winding-one cycles, each of length at
least three.  Finally, if positive angles on such a cycle sum to $\pi$ and real numbers $d_i$ sum to
zero, then
\begin{equation}\label{eq:cot-cycle}
   \sum_i\cot(\alpha_i)d_i^2\ge0,
\end{equation}
with equality only when all $d_i=0$.  The last inequality is the elementary weighted
Cauchy--Schwarz/cotangent-cycle lemma; the winding-one statement supplies exactly its hypotheses.

Version~3 of the companion proves that the identity holds at admissible collisions
\cite[Prop.~9 and its last paragraph]{GuetzGradient}. For
the derivative we need it as an identity of smooth functions near a collision, which holds for three
separate reasons which it is worth keeping apart.

First, the \emph{target} stays in the domain of $R_f$: $X=\Meas_f(\theta)$ lies in the open positroid
cell at every admissible tuple (\S\ref{sec:collision}; \cite[Prop.~4.2, Def.~1.8, Lem.~5.13]{Galashin}),
so the left twist and the necklace Pl\"ucker coordinates remain regular and nonzero there.

Second, the \emph{formula} acquires no vanishing factor. The crossing-only necklace exponents, part of the
row-difference proposition of the companion paper \cite{GuetzGradient}, say that, on necklace rows, every noncrossing pair has exponent zero while
a directed crossing $p\to q$ contributes $-\mathbf1_{r\in(s_p,s_q]}$: a pair in neither Mis class nor the
crossing class is absent from \cite[Prop.~5.12, eq.~(5.8)]{Galashin} outright, while the two Mis supports
are empty on necklace rows. An admissible collision is necessarily between noncrossing labels, so the
bracket it kills is not merely a common factor to be cancelled after specialization --- it does not occur
in the necklace expression at all. Every crossing bracket still has absolute value $2\sin\alpha_e>0$.
Hence both sides of \eqref{eq:gradient-observable} are smooth functions of the angles near the collision:
the logarithms involved are logarithms of absolute values of nonvanishing quantities, which are smooth
but not regular functions in the algebraic sense. The identity holds at the generic admissible tuples.
These are dense in the open set of admissible ambient tuples, whose non-generic points lie on a locally finite
family of hyperplanes $\theta_p-\theta_q\in\pi\mathbb Z$, so by continuity it holds on a whole neighbourhood of the
collision in that ambient set, and it may be differentiated there; no rank-semicontinuity argument is used.
The extension is made among ambient tuples, before normalizing: density of generic tuples in the ambient set
does not by itself give their density in a gauge slice.

Third, the \emph{source} differential exists: by Proposition~\ref{prop:regular-meas} the map $\Meas_f$ is
regular on $\Theta_f^{\circ}$, collisions included, so differentiating \eqref{eq:gradient-observable} is
legitimate and no velocity is lost. No coefficient frame is chosen at any point.

\begin{proof}[Proof of Corollary~\ref{thm:l1}]
Let $h$ be an angle velocity in the kernel of the intrinsic differential, which exists at every point of
$\Theta_f^{\circ}$ by Proposition~\ref{prop:regular-meas}; on the strict locus it is the
same differential represented by \eqref{eq:gauged-differential}--\eqref{eq:gauged-kernel}.  Since $R_f$
is smooth at the resulting open-cell point, differentiating~\eqref{eq:gradient-observable} gives
\[
   0=B\operatorname{diag}(\cot\alpha_e)B^{\mathsf T}h.
\]
The rest is the companion's computation of the kernel of $B\operatorname{diag}(\cot\alpha_e)B^{\mathsf T}$
\cite{GuetzGradient}, which we repeat. Taking the quadratic form and using the edge-disjoint winding-one
partition yields
\[
 0=\sum_{\text{cycles }Z}\ \sum_{e=(p,q)\in Z}
     \cot(\alpha_e)(h_q-h_p)^2.
\]
On each lifted cycle the positive gaps $\alpha_e$ telescope to $\pi$, while the differences
$h_q-h_p$ telescope to zero.  Equation~\eqref{eq:cot-cycle} makes every cycle sum nonnegative and says
that equality forces $h_q=h_p$ on every edge of that cycle.  Since their total is zero, this holds on
every crossing edge, so $h$ is constant on each connected component.  Conversely those component
constants are exactly Galashin's source-gauge shifts.  Thus the kernel equality holds; its dimension is
$c_f$, giving rank $n-c_f$.  The tan-coordinate statement follows from
$\dot x_p=(1+x_p^2)h_p$.
\end{proof}

\begin{remark}[dependencies]\label{rem:gaps}
Corollary~\ref{thm:l1} applies at every real admissible tuple, including admissible collisions, and is
logically independent of Corollaries~\ref{thm:main} and~\ref{thm:hall}. Its external inputs are
Galashin's Proposition~\ref{prop:regular-meas} and his construction of the critical cell
\cite[Def.~1.8, Prop.~4.2, Lem.~5.13]{Galashin}. Its inputs from the companion paper
\cite{GuetzGradient} are the gradient observable and identity~\eqref{eq:gradient-observable}, with the
crossing-only necklace exponents and the row-difference identity behind them, and the kernel of the
Hessian, with the winding-one partition and the cotangent-cycle inequality behind it; the corollary is
these results differentiated once. They are proof candidates whose external review is still pending.
Nothing in \S\ref{sec:collision} beyond Proposition~\ref{prop:regular-meas} and the open-cell membership is
used, and nothing in \S\ref{sec:frames}: Theorem~\ref{thm:confluent} and Remark~\ref{rem:collapsed-frame} serve the
finite illustration only, not the proof.

The corollary does \emph{not} claim that every ordinary coefficient frame is regular at a collision --- and
indeed $H(\theta)$ need not be. What is claimed is that no such presentation singularity can create an
excess kernel, because the differential being computed is the intrinsic one.
\end{remark}

\subsection{Ordinary coefficient frames at a collision}\label{sec:frames}
Galashin's confluent basis theorem gives the value of $\Meas_f$ at an $f$-degenerate tuple.

\begin{theorem}[{\cite[Thm.~6.9]{Galashin}}]\label{thm:confluent}
Let $f$ be loopless and let $t\in\Theta_f^{\circ}$. For $r\in[n]$ let
$m_r=\#\{q\in J_r: v_q=v_r\}$ be the multiplicity with which $(t-v_r)$ divides $\Gamma_r$, and set
$u^{(r)}_{f,t}=\Gamma^{(m_r)}_{f,t}(v_r)\big|_{\operatorname{supp}_f(r)}$. Then for each $r$ the vectors
$\{u^{(p)}_{f,t}: p\in I_r\}$ form a basis of $\Meas_f(t)$.
\end{theorem}

Galashin's printed proof of Theorem~6.9 is one sentence: it says the proof is obtained by
modifying the details of \cite[Proof of Thm.~6.1]{GalashinIsing} in a straightforward fashion,
rather than writing out that modification. We use Theorem~\ref{thm:confluent} as a published
input and claim no independent replacement proof.

Theorem~\ref{thm:confluent} evaluates $\Meas_f$ at a fixed degenerate tuple, and does not by itself
produce a frame varying differentiably in the ambient angle variables: the integer $m_r$ jumps as the
collision pattern changes, so the formula for $u^{(r)}$ is discontinuous across the collision stratum.
It is therefore natural to look for a normalized coefficient chart that is regular at the collision. That
is not necessary, and we do not use one: the differential we need is the intrinsic one of
\S\ref{sec:collision}.

\begin{remark}[a bad presentation, and finite checks of it]\label{rem:collapsed-frame}
It is worth recording concretely what happens if one ignores Proposition~\ref{prop:regular-meas} and
works with a coefficient frame instead. Working in $t_p=e^{i\theta_p}$ with $B_r(t)=F(t)[:,I_r]$, one may
form the normalized chart $A_r(t)=\operatorname{adj}(B_r(t))F(t)/\det B_r(t)$, reducing each entry as a
rational function in the \emph{independent} variables $t_1,\dots,t_n$ \emph{before} any coordinates are
set equal. Reducing before specializing keeps the ambient variables, so the chart can be differentiated in
directions transverse to the collision stratum; imposing $\theta_p=\theta_q$ first leaves a function on
the stratum only. For $\bar f=(3,5,2,1,4)$ of rank $3$ at $\tan(\theta/2)=(1/5,2/5,3/5,2/5,4/5)$, an
admissible collision of the labels carrying $2/5$: all five necklace bases give a chart regular at the
collision and agreeing with the normalized Theorem~\ref{thm:confluent} basis, the realified Jacobian is
$12\times5$ of rank $4$ with kernel $\Span\{(1,1,1,1,1)\}$, and the transverse split velocity
$h=(0,1,0,-1,0)$ has nonzero image.

The ordinary frame fails at the same point, and an exact computation shows how. In the real chart
$x=\tan\theta$ of \S\ref{sec:l1legs} the coefficient matrix $C(x)$ has rank $2<3$ there, so its row span
is not a point of $\Gr(3,5)$ and \eqref{eq:gauged-kernel} no longer characterizes the kernel of
$d\Meas_f$. The linear system \eqref{eq:gauged-kernel} in the joint unknowns $(T,\delta)$ has a
$4$-dimensional solution space at the collision, against $1$ at the strict ordered tuple
$x=(-5,-2,1,4,7)$ and at the four nearby tuples that move the colliding parameters to $2/5+\varepsilon$
(label $2$) and $2/5-\varepsilon$ (label $4$), $\varepsilon\in\{\pm1/100,\pm1/50\}$. The excess is not a
velocity: at the collision three of the four dimensions vary $T$ alone, on a complement of the column
span of $C(x)$, and at all of these points the projection of the solution space to the node velocities
$\delta$ is the line spanned by $(1+x^2)\mathbf 1$, the kernel of Corollary~\ref{thm:l1}. At this collision the rank drop of the frame therefore appears as
non-uniqueness of $T$, not as a larger kernel: the count $4$ is not the dimension of a kernel of
$d\Meas_f$.

Separately, an exact census checks the reduced chart, not the collapsed system, at $10{,}503$ collision witnesses
for the loopless $f$ on $[n]$, $2\le n\le6$, without coloops; every witness passed. Through $n=4$ the check covers every admissible lift and ordering, and for $n=5,6$ it uses one canonical witness per partition. Aggregate counts and the empty failure list are archived under DOI
\CertDOI. The census is a \emph{finite} observation. It does not rule out exceptional points inside a
positive-dimensional stratum, for cells with coloops, or for larger $n$, and consequently no uniform statement about
the regularity of $A_r$ is claimed or used. Corollary~\ref{thm:l1} rests on Proposition~\ref{prop:regular-meas}, not
on this chart.
\end{remark}

\subsection{The circle chart and the anchor identity}\label{sec:circle}
The following identity is not used in the proof of Corollary~\ref{thm:l1}; we record it because it
identifies, in closed form, exactly which projective vector fields solve the gauged
equation~\eqref{eq:gauged-kernel} on a single necklace step, and because the natural coordinate for that
computation is the circle coordinate rather than the tangent coordinate of \S\ref{sec:l1legs}.
Write
\[
   z_p=e^{2i\theta_p}=\frac{1+ix_p}{1-ix_p},
   \qquad Q_r(Z)=\prod_{p\in J_r}(Z-z_p),
\]
Up to the common $t$-basis factor, the $r$th Fourier
column is $a_rQ_r$ (this is Galashin's Fourier basis \cite[\S6.2]{Galashin}), where
\[
   a_r=\ep_r(2i)^{-(k-1)}\prod_{p\in J_r}e^{-i\theta_p}.
\]
Since $\dot z_p=2iz_ph_p$ and $\dot a_r/a_r=-i\sum_{p\in J_r}h_p$, multiplication of the differentiated
column by $i/a_r$ gives the gauged row formula
\begin{equation}\label{eq:circle-gauged}
   R_r=\left(\sum_{p\in J_r}h_p\right)Q_r
       +2\sum_{p\in J_r}z_ph_p\frac{Q_r}{Z-z_p}.
\end{equation}
Thus the equation $TQ_r=R_r$ linearizes the gauged measurement differential in the $z$-chart.  The identity
\[
   (1+x^2)\frac{dz}{dx}=2iz
\]
shows explicitly that $\dot z\propto z$ and $\dot x\propto1+x^2$ are the same angle translation.

Now restrict attention to angle velocities induced by an infinitesimal projective field on the circle,
\[
   v(z)=\alpha+\beta z+\gamma z^2,
   \qquad h_p=\frac{v(z_p)}{2z_p},
\]
which is the class of velocities for which the derivative part of~\eqref{eq:circle-gauged} is one
first-order operator common to all columns.
For $Q=\prod_{p\in J}(Z-z_p)$, direct polynomial division in~\eqref{eq:circle-gauged} gives
\begin{equation}\label{eq:rii-full}
 R_Q=v(Z)Q'(Z)-(k-1)\gamma ZQ(Z)
 +\frac{\alpha S^-_J-\gamma S^+_J-(k-1)\beta}{2}\,Q(Z),
 \qquad S^\pm_J=\sum_{p\in J}z_p^{\pm1}.
\end{equation}
The first two terms are $T_0Q$ for the first-order operator $T_0F=vF'-(k-1)\gamma ZF$, the same for every
column; the last is $c_rQ_r$, with a scalar $c_r=\tfrac12(\alpha S^-_{J_r}-\gamma S^+_{J_r}-(k-1)\beta)$ that
depends on the column. A common first-order part is not yet a common linear operator. A linear operator $T$
with $TQ_r=R_r$ for every $r$ exists exactly when $S=T-T_0$ satisfies $SQ_r=c_rQ_r$ for every $r$, and this
forces $c_r$ to be constant on each connected component of the column matroid of $(Q_r)$, which is $\Mf$ at a
generic admissible tuple: if $Q_{r_1},\dots,Q_{r_m}$ form a circuit, their dependence
$\sum_i\mu_iQ_{r_i}=0$ is unique up to scale and has every $\mu_i\ne0$, and applying $S$ gives the dependence
$\sum_i\mu_ic_{r_i}Q_{r_i}=0$, which must be a multiple of it, so $c_{r_1}=\dots=c_{r_m}$; two elements of one
connected component lie on a common circuit. Conversely, constants on the components define $S$, since the
spans of the components form a direct sum equal to $W$. So even an arbitrary residual operator gives nothing
new: when $\Mf$ is connected, a common operator exists exactly when
\begin{equation}\label{eq:rii-anchor}
   E_r:\qquad \alpha S^-_{J_r}-\gamma S^+_{J_r}=d
\end{equation}
is independent of $r$, and then $T=T_0+c$ for the common value $c$.  If a necklace step replaces $b$ by $a$, subtracting consecutive equations gives
\[
   E_{r+1}-E_r=-\frac{(z_a-z_b)\,(\alpha+\gamma z_az_b)}{z_az_b},
\]
a nonzero node-difference times $\alpha+\gamma z_az_b$.  Hence two necklace steps with distinct anchor
products $z_az_b$ force $\alpha=\gamma=0$, leaving $v(z)=\beta z$ and $h_p=\beta/2$: a genuine component
angle shift. This is a closed-form rigidity statement for projective velocities when $\Mf$ is connected,
but it is conditional on the existence of two distinct anchor products, and it says nothing at a
collision. Corollary~\ref{thm:l1} supersedes it in both respects.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs,
text and verification code were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic
Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking
work produced by the other. The author designed and directed the research program. \par
The decision to circulate this document is the author's; the mathematics itself awaits external
verification. Accordingly, the results are offered as \emph{proof candidates pending external review},
and no claim in this document should be treated as established until that review has occurred.


\begin{thebibliography}{9}
\bibitem{Galashin} P.~Galashin, \emph{Critical varieties in the Grassmannian}, Comm.\ Math.\ Phys.\
  \textbf{401} (2023), 3277--3333; arXiv:2102.13339v2. (All numbered results cited here are those of
  arXiv~v2.)
\bibitem{GalashinIsing} P.~Galashin, \emph{A formula for boundary correlations of the critical
  Ising model}, Probab.\ Theory Related Fields \textbf{182} (2022), no.~1--2, 615--640;
  arXiv:2010.13345.
\bibitem{Lovett} S.~Lovett, \emph{MDS matrices over small fields: A proof of the GM-MDS conjecture},
  Proc.\ FOCS 2018, 194--199; arXiv:1803.02523v2. Published as \emph{Sparse MDS matrices over small
  fields: a proof of the GM-MDS conjecture}, SIAM J.\ Comput.\ \textbf{50} (2021), 1248--1262. (The
  numbered results cited here are those of arXiv~v2; Theorem 1.2 was added at v2.)
\bibitem{DauSongYuen} S.~H.~Dau, W.~Song, and C.~Yuen, \emph{On the existence of MDS codes over small
  fields with constrained generator matrices}, Proc.\ IEEE Int.\ Symp.\ Inform.\ Theory (ISIT) 2014,
  1787--1791; arXiv:1401.3807.
\bibitem{YildizHassibi} H.~Yildiz and B.~Hassibi, \emph{Optimum linear codes with support-constrained
  generator matrices over small fields}, IEEE Trans.\ Inform.\ Theory \textbf{65} (2019), 7868--7875.
\bibitem{Postnikov} A.~Postnikov, \emph{Total positivity, Grassmannians, and networks}, arXiv:math/0609764.
\bibitem{KnutsonLamSpeyer} A.~Knutson, T.~Lam, and D.~E.~Speyer, \emph{Positroid varieties:
  juggling and geometry}, Compos.\ Math.\ \textbf{149} (2013), no.~10, 1710--1752.
\bibitem{Oh} S.~Oh, \emph{Positroids and Schubert matroids}, J.\ Combin.\ Theory Ser.\ A 118 (2011);
  arXiv:0803.1018.
\bibitem{GuetzGradient} A.~Guetz, \emph{Galashin's Conjecture~4.3 via a convex gradient}, companion
  preprint, version~4, December 15, 2026, DOI \CLHDOI. (Earlier versions carry other titles; the numbered
  results cited here are those of versions~3 and~4.)
\end{thebibliography}
\end{document}